\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,enumitem}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={The Cardy-Ziff law for the areas of critical planar clusters},pdfauthor={Yan Ru Pei},pdfkeywords={critical percolation, cluster hulls, enclosed area, conformal loop ensemble, random-cluster model}}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}

\numberwithin{equation}{section}
\setlist[enumerate]{label=(\roman*),itemsep=2pt,topsep=4pt}

\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathbb T}
\newcommand{\C}{\mathbb C}
\newcommand{\Pp}{\mathbb P}
\newcommand{\E}{\mathbb E}
\newcommand{\dd}{\mathrm d}
\newcommand{\eps}{\varepsilon}
\newcommand{\cF}{\mathcal F}
\newcommand{\cell}{\mathcal C}
\newcommand{\GC}{\Gamma_{\C}}

\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\dist}{\operatorname{dist}}

\newcommand{\inter}{\operatorname{int}}
\newcommand{\CR}{\mathrm{CR}}
\newcommand{\CLE}{\mathrm{CLE}}
\newcommand{\Jm}{J^{\cap}}
\newcommand{\Js}{J^{\subset}}
\newcommand{\paperdoi}{10.5281/zenodo.25582860}
\makeatletter\g@addto@macro\bfseries{\boldmath}\makeatother

\title{The Cardy--Ziff law for the areas of critical planar clusters}
\author{Yan Ru Pei\\[2pt]\small\href{mailto:yanrpei@gmail.com}{\texttt{yanrpei@gmail.com}}}
\date{December 23, 2026\\[3pt]\small\href{https://doi.org/\paperdoi}{\texttt{https://doi.org/\paperdoi}}}
\begin{document}
\maketitle

\begin{abstract}
Cardy and Ziff predicted that in critical percolation the number of clusters per unit area whose outer boundary encloses an area larger than \(A\) is asymptotic to \(C/A\), with \(C=1/(8\sqrt3\,\pi)\). We prove this for site percolation on the triangular lattice. We also prove the corresponding law of large numbers for the loops of \(\CLE_\kappa\) in a bounded simply connected domain, for all \(8/3<\kappa<8\), in mean square and, if the boundary is not too rough, almost surely. The constant is the one of Cardy and Ziff, and it comes from the theorem of Schramm, Sheffield and Wilson on the conformal radii of nested loops. For the clusters of the critical random-cluster model on the square lattice with \(1\le q<4\) we obtain the law from a recent preprint of OpenAI on the scaling limit of the loops. It is not yet refereed, and a public audit disputes its proof. The other results do not depend on it.
\end{abstract}

\section{Introduction}\label{sec:intro}

\subsection{Percolation and conformal loop ensembles}\label{sec:main}

Let \(n(A)\) be the mean number, per unit area, of the open clusters of a critical planar percolation model whose outer boundary encloses an area larger than \(A\). Cardy and Ziff \cite{CZ} predicted that
\begin{equation}\label{eq:CZ}
 n(A)\sim\frac CA\quad(A\to\infty),\qquad C=\frac1{8\sqrt3\,\pi}=0.02297\ldots,
\end{equation}
with the same \(C\) for all lattices. Their derivation uses Coulomb gas methods, which they describe as not rigorous, and they confirmed the constant by simulation. Ziff \cite{Ziff} gave a second heuristic derivation for percolation, from the mean number of clusters that cross a long strip. Cardy and Ziff also found similar laws for Ising and Potts clusters. The law is the starting point of the theory of hull areas in two-dimensional coarsening \cite{ABCS,Cardy}.

We prove \eqref{eq:CZ} for the triangular lattice \(\T\), with edges of length one.

\begin{theorem}\label{thm:perc}
Let \(n(A)\) be the mean number, per unit area, of the open clusters of critical site percolation on \(\T\) whose outer boundary encloses an area larger than \(A\). Then
\[
 \lim_{A\to\infty}A\,n(A)=\frac1{8\sqrt3\,\pi}.
\]
\end{theorem}

By the ergodic theorem \(n(A)\) is also the almost sure limit of the number of such clusters in a large box, divided by the area of the box.

The analogue in the continuum concerns the conformal loop ensembles \(\CLE_\kappa\), \(8/3<\kappa<8\), introduced by Sheffield \cite{She}. Such an ensemble is a random countable collection of loops in a simply connected domain that do not cross each other, and its law is invariant under conformal maps. The loops are simple and disjoint for \(\kappa\le4\), and touch themselves and each other for \(\kappa>4\). We always mean the nested version, in which every loop contains further loops: they form an independent copy of the ensemble in each domain that the loop surrounds. A loop \(\ell\) \emph{surrounds} a point if the point is not on \(\ell\) and the winding number of \(\ell\) around it is not zero. We write \(\inter\ell\) for the set of these points and \(|\ell|\) for its area. Let
\begin{equation}\label{eq:C}
 C_\kappa=\frac{|\kappa-4|}{16\pi}\cot\Bigl(\pi\Bigl|1-\frac4\kappa\Bigr|\Bigr)\quad(\kappa\ne4),\qquad C_4=\frac1{4\pi^2}.
\end{equation}

\begin{theorem}\label{thm:cle}
Let \(8/3<\kappa<8\), let \(D\) be a bounded simply connected domain, and let \(N_D(a)\) be the number of loops of \(\CLE_\kappa\) in \(D\) that enclose an area larger than \(a\). Then
\[
 a\,N_D(a)\longrightarrow2C_\kappa|D|\quad\text{in }L^2\text{ as }a\to0 .
\]
If \(\int_D\log^+\bigl(1/\dist(z,\partial D)\bigr)\,\dd z<\infty\), then the convergence is also almost sure.
\end{theorem}

The integral is finite for example if \(\partial D\) has upper Minkowski dimension less than two. The factor \(2\) appears because the theorem counts all loops. Theorem~\ref{thm:perc} and the constants of \cite{CZ} count only the outer boundaries of clusters of one kind, which are half of all loops. With this convention \(C_\kappa\) agrees with the constants in \cite[Table~1]{CZ}: \(C_6=1/(8\sqrt3\,\pi)\) for percolation, \(C_3=1/(16\sqrt3\,\pi)\) for Ising spin clusters, and \(C_{16/3}=1/(12\pi)\), \(C_{24/5}=\sqrt3/(20\pi)\) and \(C_4=1/(4\pi^2)\) for the random-cluster model with \(q=2\), \(3\) and \(4\).

\subsection{The random-cluster model on the square lattice}\label{sec:fk}

\begin{theorem}[using the preprint {\cite[Theorem~1.1(ii)]{OAI}}]\label{thm:fk}
Let \(1\le q<4\) and \(\kappa=4\pi/\arccos(-\sqrt q/2)\). For the critical random-cluster model on \(\Z^2\), the mean number \(n(A)\), per unit area, of the open clusters whose outer boundary encloses an area larger than \(A\) satisfies \(A\,n(A)\to C_\kappa\) as \(A\to\infty\).
\end{theorem}

For \(q=1\) this is \eqref{eq:CZ} for bond percolation on \(\Z^2\). The theorem uses one result of the preprint \cite{OAI}, its Theorem~1.1(ii): the loops of the model in the plane converge to the full-plane \(\CLE_\kappa\). Theorems~\ref{thm:perc} and~\ref{thm:cle} do not use \cite{OAI}.

The preprint \cite{OAI} has not been refereed. We take the statement as given. A public audit \cite{Jardine}, carried out with AI agents, concludes that the main theorem of \cite{OAI} is not established by the proof as written. It rates this finding critical, and reports that three further AI checks tried to refute it and did not. The objection concerns the power saving in (9.7) of \cite{OAI} (Section~9.3 there, Section~7.3 in the numbering of the audit), which is used to estimate mixed second differences of a certain function. According to the audit, its derivation never uses the differences. The same argument would then also bound the function itself, which contradicts other statements of \cite{OAI}, so that some step would have to be false. We considered this objection, again with AI assistance, and do not agree with it. The reason, given in the next sentences, uses the terms of \cite[Section~9]{OAI} and is not needed elsewhere in this paper. The function contains two insertions. Each of them is a sum over the position of a marked step on a lattice path which starts at a marked boundary point \(y\) (called \(p\) there). After taking differences only finitely many positions remain, all far from \(y\), and the path from \(y\) to them carries a plain string. So an insertion then costs only a constant. For the function itself the number of positions is of the order of the inverse mesh size. In the copies which are reflected an odd number of times the text gives no bound for this sum, because there the rule for deforming the path holds only in the other winding expansion. So the argument, as written, does not give a power saving for the function itself. The point is disputed, and Theorem~\ref{thm:fk} depends on it. Our check does not replace peer review. The same input is used and discussed in \cite{Jordan}.

\subsection{The proof and earlier work}

The proof is short. Its main ingredient is a theorem of Schramm, Sheffield and Wilson \cite{SSW}. They computed the law of the logarithmic step \(B\) between the conformal radii of successive nested loops around a point, and noted that its mean agrees with a prediction of \cite{CZ} for the number of loops around a point. We have \(C_\kappa=1/(4\,\E B)\). The passage from loops around a point to loops counted by area takes one line. If each loop spreads a unit mass uniformly over the points it surrounds, then the density of loops with area larger than \(A\) is the mean of
\begin{equation}\label{eq:sum}
 \sum_{\ell\text{ surrounds }0,\ |\ell|>A}\frac1{|\ell|}.
\end{equation}
In a scale invariant ensemble the areas of the loops around \(0\) have intensity \(c\,\dd x/x\), and \eqref{eq:sum} has mean \(\int_A^\infty c\,x^{-2}\,\dd x=c/A\). Since an area scales like the square of a radius, \(c=1/(2\,\E B)\).

What has to be proved is that this survives the passage to the limit. A long loop around \(0\) can enclose a small area, and then it has a large weight in \eqref{eq:sum}. Such a loop comes close to \(0\), and arm estimates on the lattice, or an estimate of Miller, Watson and Wilson \cite{MWW1} for \(\CLE_\kappa\), show that these loops do not matter. A second point is that the topology of the limit theorem of Camia and Newman \cite{CN} does not record how many lattice loops converge to the same loop. We show that there is only one, by an estimate for five arms in a half-plane. For Theorem~\ref{thm:cle} we use the fast convergence to the full-plane \(\CLE_\kappa\), also due to Miller, Watson and Wilson \cite{MWW2}.

We have not found a proof of \eqref{eq:CZ}, or of the statements in Theorem~\ref{thm:cle}, in the literature. Results on the number of loops around a point, or of circuits around a point in the case of percolation, are in \cite{SSW,MWW1,MWW2} and in the work of Yao \cite{Yao} on first-passage percolation.

\section{Inputs on conformal loop ensembles}\label{sec:inputs}

Throughout \(8/3<\kappa<8\). In a simply connected domain \(D\ne\C\), \(\CLE_\kappa\) is the image of \(\CLE_\kappa\) in the unit disc under a conformal map \(f\), and \(\inter f(\ell)\) means \(f(\inter\ell)\), also if the boundary of \(D\) is rough. For \(z\in D\) let \(L^1,L^2,\dots\) be the loops that surround \(z\), from the outside to the inside, let \(U_j\) be the component of \(z\) in the complement of \(L^j\), with \(U_0=D\), and let \(\CR_j=\CR(U_j,z)\) be its conformal radius. Then \(U_j\subset\inter L^j\). By the Koebe theorem the inradius \(\dist(z,\partial U_j)\) is at least \(\CR_j/4\) and at most \(\CR_j\), so
\begin{equation}\label{eq:koebe}
 |L^j|\ge\frac{\pi}{16}\,\CR_j^2 .
\end{equation}
For a fixed \(z\) almost surely no loop contains \(z\), and there are infinitely many \(L^j\).

\begin{enumerate}[label=(\Alph*)]
\item\label{in:ssw} \cite[Proposition~1, Theorem~1]{SSW} Given the outermost loops, the other loops are independent \(\CLE_\kappa\)'s in the complementary components. By induction, for every stopping index \(J\) of the sequence \(L^1,L^2,\dots\) the loops in \(U_J\) are, given all loops that are not inside \(U_J\), a \(\CLE_\kappa\) in \(U_J\). The steps \(\log\CR_{j-1}-\log\CR_j\) are independent copies of a random variable \(B>0\), which has a density and an exponential tail, and
\begin{equation}\label{eq:EB}
 \frac1{\E B}=\frac{\kappa/4-1}{\pi}\cot\Bigl(\pi\Bigl(1-\frac4\kappa\Bigr)\Bigr)=4C_\kappa ,
\end{equation}
where the middle term is replaced by its limit \(1/\pi^2\) for \(\kappa=4\).
\item\label{in:geo} \cite[Corollary~3.5]{MWW1} For \(r>0\) let \(\Jm_{z,r}\) be the first \(j\) for which \(L^j\) meets the open disc \(B(z,r)\), and \(\Js_{z,r}\) the first \(j\) with \(L^j\subset B(z,r)\). Then \(\Js_{z,r}-\Jm_{z,r}\) is stochastically dominated by \(2G\), where \(G\) is a geometric random variable whose parameter depends only on \(\kappa\).
\item\label{in:plane} \cite[Theorem~A.1]{MWW2} There is a full-plane \(\CLE_\kappa\), denoted by \(\GC\), whose law is invariant under translations, rotations and scalings. For \(B(z,r)\subset D\) let \(V\) be the component of \(z\) in the complement of the loops of \(\GC\) that surround \(B(z,r)\), and \(V_D\) the same for the \(\CLE_\kappa\) in \(D\). There are \(\alpha>0\) and \(C\), depending only on \(\kappa\), and a coupling such that with probability at least \(1-C(r/\dist(z,\partial D))^\alpha\) the loops in \(V\) are mapped to the loops in \(V_D\) by a conformal map \(\varphi:V\to V_D\) with \(|\varphi'-1|\le C(r/\dist(z,\partial D))^\alpha\). Moreover \(\varphi(z)=z\). This is not in the statement of the theorem but in its proof, where all maps fix \(z\). Hence a loop \(\ell\) in \(V\) surrounds \(z\) if and only if \(\varphi(\ell)\) does. Since \(B(z,r)\subset V\) is convex, \(\varphi\) moves the points of \(B(z,r)\) by at most \(Cr(r/\dist(z,\partial D))^\alpha\). So for fixed \(r\) the loops of the \(\CLE_\kappa\) in \(B(0,R)\) that are contained in \(B(0,r)\) converge to those of \(\GC\) as \(R\to\infty\). For \(\kappa\le4\) the full-plane ensemble and this convergence are also due to Kemppainen and Werner \cite{KW}.
\end{enumerate}

The loops of \(\GC\) around \(0\) are indexed by \(\Z\). The letters \(c,C\) denote positive constants which can change from line to line. In Sections~\ref{sec:point} and~\ref{sec:cle} they depend only on \(\kappa\) and on the order \(m\) of a moment.

\section{The sum over the loops around a point}\label{sec:point}

For \(a>0\) let
\[
 S_a(z)=\sum_{\ell\text{ surrounds }z,\ |\ell|>a}\frac a{|\ell|}.
\]

\begin{lemma}\label{lem:moments}
For every \(m\) there is \(C\) such that \(\E S_a(z)^m\le C\) for \(\CLE_\kappa\) in every simply connected domain \(D\ne\C\), every \(z\in D\) and every \(a>0\), and also for \(\GC\).
\end{lemma}

\begin{proof}
Let \(r=\sqrt{a/\pi}\). A loop \(L^j\) with \(j\ge\Js_{z,r}\) lies in a disc of area \(a\) and does not contribute. The loops with \(\Jm_{z,r}\le j<\Js_{z,r}\) contribute at most \(1\) each, and by~\ref{in:geo} their number has bounded moments. If \(j<\Jm_{z,r}\), then \(L^j\) surrounds \(B(z,r)\), so \(\CR_j\ge r\), and by \eqref{eq:koebe} the contribution is at most \(16r^2/\CR_j^2\). By~\ref{in:ssw} the number of \(j\) with \(\log(\CR_j/r)\in[i,i+1)\) is the number of points of a renewal process in an interval of length one. It is dominated by a geometric variable, uniformly in \(i\) and \(D\). The corresponding weights are at most \(16e^{-2i}\). By Minkowski's inequality the sum has bounded moments.

For \(\GC\) let \(z=0\), fix \(r_0\), and couple \(\GC\) with \(\CLE_\kappa\) in \(B(0,2^k)\) by~\ref{in:plane} with \(r=r_0\). Almost surely the coupling succeeds for all large \(k\), and then the loops of \(\GC\) around \(0\) that do not surround \(B(0,r_0)\) correspond to loops whose areas differ by a factor that tends to \(1\). By Fatou's lemma the \(m\)-th moment of the part of \(S_a(0)\) from these loops is at most \(C\). Let \(r_0\to\infty\).
\end{proof}

In the same way the number of loops of \(\GC\) around \(0\) that meet \(B(0,r)\) and are not contained in its closure has moments bounded by those of \(2G\).

\begin{lemma}\label{lem:mean}
For \(\GC\) the mean number of loops around \(0\) with area in a set \(I\subset(0,\infty)\) is \(2C_\kappa\int_I\dd x/x\). In particular \(\E S_a(0)=2C_\kappa\) for every \(a>0\).
\end{lemma}

\begin{proof}
Let \(\mu(I)\) be this mean number. By Lemma~\ref{lem:moments} it is finite for compact \(I\), and scale invariance gives \(\mu(\dd x)=c\,\dd x/x\). Then \(\E S_a(0)=\int_a^\infty(a/x)\,c\,\dd x/x=c\). We have to show that \(c=2C_\kappa=1/(2\,\E B)\).

For \(0<\eps<1\) let \(N_1\) be the number of loops around \(0\) with \(\eps^2<|L^j|\le1\), and \(N_2\) the number with \(\eps<\CR_j\le1\). Then \(\E N_1=2c\log(1/\eps)\). In \(B(0,R)\) the mean number of \(j\) with \(\eps<\CR_j\le1\) tends to \(\log(1/\eps)/\E B\) as \(R\to\infty\), by~\ref{in:ssw} and Blackwell's renewal theorem. Since these numbers have bounded moments, \ref{in:plane} gives \(\E N_2=\log(1/\eps)/\E B\).

For \(x>0\) let \(M(x)\) be the number of \(j\) for which exactly one of the inequalities \(|L^j|>x^2\) and \(\CR_j>x\) holds. By scale invariance \(\E M(x)\) does not depend on \(x\). It is finite: if \(|L^j|>x^2\) and \(\CR_j\le x\), then \(L^j\) is not contained in \(B(0,r)\) with \(r=x/\sqrt\pi\). So either \(L^j\) meets \(B(0,r)\), and there are at most \(2G\) such loops in the sense above, or \(L^j\) surrounds \(B(0,r)\) and \(\CR_j\in[r,x]\). If \(|L^j|\le x^2\) and \(\CR_j>x\), then \(\CR_j\in(x,4x/\sqrt\pi]\) by \eqref{eq:koebe}. Since \(|N_1-N_2|\le M(1)+M(\eps)\), we get
\[
 \Bigl|2c-\frac1{\E B}\Bigr|\log\frac1\eps\le2\,\E M(1).
\]
Let \(\eps\to0\).
\end{proof}

\section{Percolation: proof of Theorem~\ref{thm:perc}}\label{sec:perc}

\subsection{Loops around a point}

The \emph{interfaces} of site percolation on \(\T\) are the boundaries between open and closed clusters. They are simple loops on the hexagonal lattice, and at the critical point \(p=\frac12\) all of them are finite. Let \(\cell\) be a fundamental cell of \(\T\). The mean number, per unit area, of the interfaces with a translation invariant property is
\[
 \frac1{|\cell|}\,\E\sum_\ell\frac{|\inter\ell\cap\cell|}{|\ell|},
\]
where the sum is over the interfaces with this property. By the mass transport principle it equals \(1/|\cell|\) times the mean number of these interfaces whose lowest left-most vertex is in \(\cell\), and by the ergodic theorem it is the almost sure limit of their number in a large box, divided by the area of the box. So the mean number \(n_*(A)\), per unit area, of all interfaces with \(|\ell|>A\) satisfies
\begin{equation}\label{eq:mt}
 A\,n_*(A)=\frac1{|\cell|}\int_\cell\E S^\T_A(z)\,\dd z,\qquad S^\T_A(z)=\sum_{\ell\text{ surrounds }z,\ |\ell|>A}\frac A{|\ell|}.
\end{equation}
Each interface is the outer boundary of exactly one cluster, open or closed, and at \(p=\frac12\) the two kinds have the same law. So \(n(A)=n_*(A)/2\), and it is enough to show
\begin{equation}\label{eq:goal}
 \E S^\T_A(z)\longrightarrow2C_6\qquad(A\to\infty),\ \text{uniformly in }z\in\cell .
\end{equation}

We use the following bound. There are \(c_n\) and \(\lambda_n\) with \(\lambda_n\to\infty\) such that for all \(x\) and \(1\le r<R\)
\begin{equation}\label{eq:cross}
 \Pp\bigl(n\text{ disjoint pieces of interfaces cross }B(x,R)\setminus B(x,r)\bigr)\le c_n\Bigl(\frac rR\Bigr)^{\lambda_n}.
\end{equation}
Indeed, follow each of the \(n\) pieces along its clockwise side. This gives \(n\) monochromatic arms, which are disjoint because they lie in different sectors, and \eqref{eq:cross} follows from the Russo--Seymour--Welsh theorem and Reimer's inequality \cite{Reimer}.

\begin{lemma}\label{lem:K}
Let \(K_k\) be the number of interfaces that surround \(z\) and have diameter in \([2^k,2^{k+1})\), and let \(K_{i,k}\), \(0\le i\le k\), be the number of those among them whose distance from \(z\) is in \([2^i,2^{i+1})\), or less than \(2\) if \(i=0\). Then \(\sup_{k,z}\E K_k^m<\infty\) for all \(m\), and there is \(\alpha\in(0,2)\) with \(\E K_{i,k}^2\le C2^{-\alpha(k-i)}\).
\end{lemma}

\begin{proof}
Fix \(n_0\) with \(\lambda_{n_0}>2m+2\), and let \(0<\eta<\frac18\). Cover \(B(z,2^{k+1})\) by at most \(C\eta^{-2}\) discs of radius \(\eta2^k\), and let \(t=Cn_0\eta^{-2}\). If \(\eta2^k<1\), then \(t\) is larger than \(Cn_04^k\), and for a suitable \(C\) there cannot be \(t\) disjoint interfaces in \(B(z,2^{k+1})\). So let \(\eta2^k\ge1\). Every interface counted in \(K_k\) meets one of the discs, say \(B(x,\eta2^k)\), and crosses \(B(x,2^k/4)\setminus B(x,\eta2^k)\), since its diameter is at least \(2^k\). If \(K_k>t\), then one disc is met by \(n_0\) of them. By \eqref{eq:cross}
\[
 \Pp(K_k>t)\le C\eta^{-2}c_{n_0}(4\eta)^{\lambda_{n_0}}\le C\,t^{1-\lambda_{n_0}/2},
\]
and \(\lambda_{n_0}/2-1>m\). This gives the first claim. If \(i\le k-3\), an interface counted in \(K_{i,k}\) crosses \(B(z,2^{k-2})\setminus B(z,2^{i+1})\), so \(\Pp(K_{i,k}\ge1)\le C2^{-2\alpha(k-i)}\) for some \(\alpha>0\). By the Cauchy--Schwarz inequality \(\E K_{i,k}^2\le(\E K_k^4)^{1/2}\,\Pp(K_{i,k}\ge1)^{1/2}\).
\end{proof}

\begin{lemma}\label{lem:ui}
\(S^\T_A(z)\) is bounded in \(L^2\), uniformly in \(A\ge1\) and \(z\). The part of it that comes from interfaces of diameter at least \(M\sqrt A\) has \(L^2\) norm at most \(CM^{-\alpha/2}\), for \(M\ge1\).
\end{lemma}

\begin{proof}
Let \(A=4^s\). An interface with \(|\ell|>A\) has diameter at least \(\sqrt A\), and so it is counted in some \(K_{i,k}\) with \(k\ge s-1\). It surrounds \(B(z,2^i)\) if \(i\ge1\). So its contribution to \(S^\T_A(z)\) is at most \(\min(1,4^{s-i})\). By Lemma~\ref{lem:K} and Minkowski's inequality the \(L^2\) norm of the contribution of all interfaces counted in \(K_k\) is at most
\[
 C\sum_{i\le s}2^{-\alpha(k-i)/2}+C\sum_{s<i\le k}4^{s-i}\,2^{-\alpha(k-i)/2}\le C2^{-\alpha(k-s)/2},
\]
because \(\alpha/2<2\). Sum over \(k\ge s-1\), or over \(k\) with \(2^{k+1}>M2^s\).
\end{proof}

\subsection{Two interfaces do not merge}

The distance of two closed curves is the uniform distance, minimized over all parametrizations.

\begin{lemma}\label{lem:merge}
Fix \(M\). The probability that there are two different interfaces of critical percolation on \(\delta\T\) that surround \(0\), lie in \(B(0,M)\), have diameter at least \(1\) and have distance at most \(\eps\) from each other tends to \(0\) as \(\eps\to0\), uniformly in \(\delta\le\eps\).
\end{lemma}

\begin{proof}
Two such interfaces are disjoint and nested. Let \(\ell\) be the outer and \(\ell'\) the inner one. Choose the first coordinate such that vertical lines through sites are lattice lines, and let \(x\) be a point of \(\ell\) with the largest first coordinate. Both loops lie in the half-plane to the left of \(x\), and \(\ell'\) has a point within distance \(\eps\) of \(x\). So in this half-plane each of the two loops crosses the half-annulus around \(x\) with radii \(2\eps\) and \(\frac18\) at least twice. The four pieces of interface are disjoint. Each of them has an open path on one side and a closed path on the other. If the two paths between consecutive pieces have the same colour, keep one of them, and otherwise keep both. In this way we find at least five disjoint arms with alternating colours, and they lie in the half-plane shifted to the right by \(2\delta\).

Cover \(B(0,M)\) by \(CM^2\eps^{-2}\) squares of side \(\eps\). If \(x\) is in a given square, then there are five alternating arms from distance \(C\eps\) to distance \(\frac1{16}\) from the square, in the half-plane to the left of the first vertical lattice line that lies to the right of the square at distance at least \(2\delta\). This half-plane depends only on the square. By Reimer's inequality the probability of these arms is at most the probability of three alternating arms in the half-plane times the probability of one arm. The three-arm probability in a half-plane from the origin to distance \(N\) is of order \(N^{-2}\) \cite[Theorem~23(2)]{N}, and by quasi-multiplicativity \cite[Proposition~16 and Section~4.6]{N} it is at most \(C(n/N)^2\) from distance \(n\) to distance \(N\). So here it is at most \(C\eps^2\). The one-arm probability is at most \(C\eps^\alpha\) with \(\alpha>0\). The sum over the squares is at most \(CM^2\eps^\alpha\).
\end{proof}

\subsection{Conclusion}

Let \(\delta=A^{-1/2}\) and scale the lattice by \(\delta\), so that the condition \(|\ell|>A\) becomes \(|\ell|>1\). By the theorem of Camia and Newman \cite[Theorems~1 and~6]{CN}, which builds on that of Smirnov \cite{Smirnov}, the interfaces on \(\delta\T\) converge in law to a process of loops in the plane, for the Hausdorff distance between closed sets of curves. This process is the limit as \(R\to\infty\) of the scaling limits in \(B(0,R)\), which are \(\CLE_6\) \cite{CN2,SSW}. By~\ref{in:plane} it is \(\GC\) with \(\kappa=6\). By Skorokhod's theorem we may assume that the convergence is almost sure. The scaled points \(\delta z\), \(z\in\cell\), tend to \(0\).

We first show that almost surely only finitely many loops of \(\GC\) of diameter at least \(\frac12\) meet a given disc \(B(0,R)\). As in the proof of Lemma~\ref{lem:K}, with a covering of \(B(0,R)\) by small discs, \eqref{eq:cross} shows that the number of interfaces on \(\delta\T\) of diameter at least \(\frac14\) that meet \(B(0,2R)\) is bounded in probability, uniformly in \(\delta\). If \(\GC\) has \(n\) different loops of diameter at least \(\frac12\) that meet \(B(0,R)\), then these have positive distances, and for small \(\delta\) there are \(n\) different interfaces close to them. So \(n\) is bounded in probability.

Choose \(M\) such that almost surely no loop of \(\GC\) around \(0\) has diameter exactly \(M\). This excludes at most countably many values. By Lemma~\ref{lem:mean} almost surely no loop of \(\GC\) around \(0\) has area exactly \(1\), and \(0\) is on no loop.

Let \(\gamma\) be a loop of \(\GC\) that surrounds \(0\), and suppose that interfaces \(\ell_\delta\) converge to \(\gamma\). For each point that is not on \(\gamma\) the winding number of \(\ell_\delta\) converges to that of \(\gamma\). Since the loops of \(\CLE_6\) have dimension \(7/4\) \cite{CN,Beffara}, \(\gamma\) has area zero. So \(|\ell_\delta|\to|\gamma|\), and \(\ell_\delta\) surrounds \(0\) for small \(\delta\). By Lemma~\ref{lem:merge} there is only one interface close to \(\gamma\), except on an event whose probability tends to \(0\).

Conversely, let \(\ell_\delta\) be interfaces around \(0\) with area larger than \(1\) and diameter at most \(M\), along a sequence \(\delta\to0\). They are within distance \(o(1)\) of loops of \(\GC\) of diameter at least \(\frac12\) that meet \(B(0,2M)\). There are finitely many of these, so along a subsequence \(\ell_\delta\) converges to one of them, \(\gamma\). Since \(0\) is not on \(\gamma\), \(\gamma\) surrounds \(0\), and \(|\gamma|=\lim|\ell_\delta|\ge1\), so \(|\gamma|>1\). In the same way \(\gamma\) has diameter less than \(M\).

Hence the part of \(S^\T_A(z)\) from interfaces of diameter at most \(M\sqrt A\) converges in probability to the corresponding part of \(S_1(0)\) for \(\GC\), uniformly in \(z\in\cell\). By Lemma~\ref{lem:ui} the means converge as well, and the remaining part of \(\E S^\T_A(z)\) is at most \(CM^{-\alpha/2}\). The remaining part of \(\E S_1(0)\) tends to \(0\) as \(M\to\infty\) by Lemma~\ref{lem:moments}. So \(\E S^\T_A(z)\to\E S_1(0)=2C_6\) by Lemma~\ref{lem:mean}. This is \eqref{eq:goal}, and Theorem~\ref{thm:perc} follows. \qed

\section{Loops in a domain: proof of Theorem~\ref{thm:cle}}\label{sec:cle}

Let \(D\) be a bounded simply connected domain and \(d(z)=\dist(z,\partial D)\). By Fubini's theorem
\begin{equation}\label{eq:fub}
 a\,N_D(a)=\int_DS_a(z)\,\dd z .
\end{equation}

\begin{lemma}\label{lem:rate}
There is \(\beta>0\) such that \(|\E S_a(z)-2C_\kappa|\le C\bigl(\sqrt a/d(z)\bigr)^\beta\) for all \(z\in D\) and \(a>0\).
\end{lemma}

\begin{proof}
Let \(r=(\sqrt a\,d(z))^{1/2}\) and \(\eta=(r/d(z))^\alpha=(\sqrt a/d(z))^{\alpha/2}\), with \(\alpha\) from~\ref{in:plane}. We may assume that \(\sqrt a<d(z)/4\) and that \(\eta\) is small, since otherwise Lemma~\ref{lem:moments} gives the bound.

The loops that surround \(B(z,r)\) have \(\CR_j\ge r\). As in the proof of Lemma~\ref{lem:moments} their contribution to \(S_a(z)\) has mean at most \(Ca/r^2=C\sqrt a/d(z)\), in \(D\) and for \(\GC\). For the other loops use the coupling~\ref{in:plane}. If it succeeds, then \(|\varphi(\ell)|=\int_{\inter\ell}|\varphi'|^2\), and so the areas of corresponding loops differ by a factor in \([1-C\eta,1+C\eta]\). Then the two sums differ by at most \(C\eta\) times the sum \(S_{a/2}(z)\) for \(\GC\), plus the number of loops of \(\GC\) around \(z\) whose area is in \([a(1-C\eta),a(1+C\eta)]\). By Lemma~\ref{lem:mean} the mean of this number is at most \(C\eta\). The coupling fails with probability at most \(C\eta\), and there we use the Cauchy--Schwarz inequality and Lemma~\ref{lem:moments}.
\end{proof}

\begin{lemma}\label{lem:cov}
For \(z,w\in D\) let \(\rho=\min(|z-w|,d(z),d(w))\). There is \(\beta>0\) such that \(|\Cov(S_a(z),S_a(w))|\le C\bigl(\sqrt a/\rho\bigr)^\beta\) for all \(a>0\).
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:moments} we may assume that \(\sqrt a<\rho/4\). Consider the loops \(L^j\) around \(z\), and write \(\Jm\) and \(\Js\) for the indices in~\ref{in:geo} for the disc \(B(z,\rho/2)\). Let \(U=U_{\Js}\), and let \(\cF\) be the \(\sigma\)-algebra of all loops that are not inside \(U\). By~\ref{in:ssw}, given \(\cF\) the loops inside \(U\) are a \(\CLE_\kappa\) in \(U\). Since \(U\subset B(z,\rho/2)\) does not contain \(w\), no loop inside \(U\) surrounds \(w\), and \(S_a(w)\) is \(\cF\)-measurable.

We claim that for some \(\beta'>0\)
\begin{equation}\label{eq:tail}
 \Pp\bigl(\CR(U,z)<t\rho\bigr)\le Ct^{\beta'}\qquad(0<t<1).
\end{equation}
Let \(\tau\) be the first \(j\) with \(\CR_j<\rho/2\). Since \(\CR(D,z)\ge\rho\), and since \(\CR_{\Jm-1}\ge\rho/2\) if \(\Jm>1\), we have \(\Jm\le\tau\). By the overshoot bound \cite[Lemma~2.8]{MWW1} \(\log(\rho/\CR_\tau)\) has an exponential tail, uniformly in \(D\) and \(z\). The steps after \(\Jm\) are independent copies of \(B\), and their number up to \(\Js\) is dominated by \(2G\). So \(\log(\CR_{\Jm}/\CR_{\Js})\) has an exponential tail by \cite[Lemma~2.9]{MWW1}, applied to \(G\) and to the sums of two successive steps, and \eqref{eq:tail} follows.

The loops around \(z\) up to \(L^{\Js}\) contribute to \(S_a(z)\) at most
\[
 Y=\sum_{j<\Jm}\frac{16a}{\CR_j^2}+(2G+1)\min\Bigl(1,\frac{16a}{\CR(U,z)^2}\Bigr).
\]
The first sum is over loops with \(\CR_j\ge\rho/2\) and has \(L^2\) norm at most \(Ca/\rho^2\), as in Lemma~\ref{lem:moments}. By \eqref{eq:tail} and the Cauchy--Schwarz inequality the \(L^2\) norm of \(Y\) is at most \(C(\sqrt a/\rho)^\beta\). By Lemma~\ref{lem:rate}, applied in \(U\), the conditional mean given \(\cF\) of the contribution of the other loops differs from \(2C_\kappa\) by at most \(C\min\bigl(1,(\sqrt a/\CR(U,z))^\beta\bigr)\), and by \eqref{eq:tail} the \(L^2\) norm of this is also at most \(C(\sqrt a/\rho)^\beta\), with a smaller \(\beta\). So \(\E[S_a(z)\mid\cF]-2C_\kappa\) has \(L^2\) norm at most \(C(\sqrt a/\rho)^\beta\). Multiply by \(S_a(w)-\E S_a(w)\), take the mean, and use Lemma~\ref{lem:moments}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:cle}]
We take the same \(\beta\) in both lemmas. By \eqref{eq:fub} and Lemmas~\ref{lem:moments}, \ref{lem:rate} and~\ref{lem:cov}
\begin{equation}\label{eq:var}
 \E\bigl(a\,N_D(a)-2C_\kappa|D|\bigr)^2\le C\iint_{D\times D}\min\Bigl(1,\Bigl(\frac{\sqrt a}{\rho(z,w)}\Bigr)^\beta\Bigr)\dd z\,\dd w+C\Bigl(\int_D\min\Bigl(1,\Bigl(\frac{\sqrt a}{d(z)}\Bigr)^\beta\Bigr)\dd z\Bigr)^2 .
\end{equation}
The right side tends to \(0\) by dominated convergence. This is the first claim.

Let \(0<\theta<1\) and \(a=\theta^k\). Then \(\sum_{k\ge0}\min(1,(\theta^{k/2}/\rho)^\beta)\le C_\theta\bigl(1+\log^+(1/\rho)\bigr)\), and
\[
 \log^+\frac1{\rho(z,w)}\le\log^+\frac1{|z-w|}+\log^+\frac1{d(z)}+\log^+\frac1{d(w)} .
\]
If \(\log^+(1/d)\) is integrable over \(D\), then the right side of \eqref{eq:var}, with \(a=\theta^k\), is summable over \(k\), and so \(\theta^kN_D(\theta^k)\to2C_\kappa|D|\) almost surely. Since \(N_D\) is decreasing, for \(\theta^{k+1}\le a\le\theta^k\)
\[
 \theta\cdot\theta^kN_D(\theta^k)\le a\,N_D(a)\le\theta^{-1}\cdot\theta^{k+1}N_D(\theta^{k+1}).
\]
Let \(k\to\infty\), and then \(\theta\to1\) along a sequence.
\end{proof}

\section{The random-cluster model: proof of Theorem~\ref{thm:fk}}\label{sec:fkproof}

Let \(1\le q<4\). The interfaces are now the loops on the medial lattice that separate the open clusters from the clusters of dual edges. We round their corners, so that they are simple and disjoint. The critical measure in the plane is unique \cite{DST}, and it is self-dual. So all interfaces are finite, and those with an open cluster directly inside have the same density as those with a dual cluster directly inside. The proof in Section~\ref{sec:perc} applies with the following two changes.

\emph{The crossing bound \eqref{eq:cross}.} The number of pieces of interface that cross \(B(x,R)\setminus B(x,r)\) is even, and the sectors between them are alternately primal and dual. By the Russo--Seymour--Welsh theorem for the random-cluster model \cite{DST} at least one piece crosses with probability at most \(C(r/R)^{c}\). Let \(k\ge1\), and fix a point \(x_0\) on the outer circle. Explore the pieces of interface that enter from the outer circle, clockwise from \(x_0\), each until it leaves the annulus, and stop when \(2k\) of them have reached the inner circle. Let \(\gamma_1\) and \(\gamma_{2k}\) be the first and the last of these \(2k\), and let \(U\) be the unexplored region between \(\gamma_{2k}\) and \(\gamma_1\) on the side of \(x_0\). Its boundary consists of an inner arc, an arc of the outer circle, and two sides. Every unexplored piece that crosses the annulus lies in \(U\) and has its outer end on this arc. One side runs along \(\gamma_{2k}\). The other runs along \(\gamma_1\) and along those pieces, among the ones explored before \(\gamma_1\), that returned to the outer circle and are not cut off from the inner circle by another such piece. (One of them may pass over \(x_0\). Then the outer arc of \(U\) ends before \(x_0\), and the pieces behind it cannot reach the inner circle.) Consecutive ones meet at a lattice point at the outer circle, because every medial edge belongs to an interface, so that the part of the circle between two consecutive ends lies in one face of the medial lattice. The colour that faces \(U\) changes only at the crossing pieces, and their number is even. So the two sides are connected paths of the same colour, say primal; the dual case is the same. If they meet, then no further piece crosses. Otherwise let \(\rho_j=2^jr\). For \(\rho\in(r,R)\) the circle of radius \(\rho\) separates the inner from the outer arc of \(U\), so it contains a crosscut of \(U\) that separates them and joins the two sides.

Consider the \(j\ge1\) with \(8\le\rho_j\le R/2\), and let \(\sigma_j\) be the last such crosscut on the circle of radius \(\rho_j\), seen from the inner arc. The sides of \(U\) are lattice paths (on the dual lattice in the dual case). The closed lattice squares that meet \(\sigma_j\) join the two sides and lie within distance \(2\) of this circle. So their boundary contains a lattice path \(\sigma_j^+\) that joins the two sides and faces the outer arc, and a lattice path \(\sigma_j^-\) that joins them and faces the inner arc. If \(j+1\) is also in this range, let \(Q_j\) be the part of \(U\) between \(\sigma_j^+\) and \(\sigma_{j+1}^-\). The \(Q_j\) are disjoint discrete quads. For \(\rho\in(\rho_j+2,\rho_{j+1}-2)\) a separating crosscut on the circle of radius \(\rho\) lies in \(Q_j\). By the length--area inequality the extremal distance in \(Q_j\) between the two sides is at most \(2\pi/\log\frac{2\rho_j-2}{\rho_j+2}\le2\pi/\log\frac75\). By \cite[Theorem~1.2]{DMT}, which holds for all boundary conditions, \(Q_j\) contains a primal path between the two sides with conditional probability at least \(\eta>0\), whatever happens outside \(Q_j\). The edges on the two sides are known to be open, and by the FKG inequality this only helps. Together with the primal paths along the two sides such a path separates the inner from the outer arc of \(U\), and then no further piece crosses. There are at least \(\log_2(R/r)-C\) such quads, and the constant \(C\) changes only the constant in the bound. So
\[
 \Pp(\text{at least }2k+2\text{ pieces})\le C\Bigl(\frac rR\Bigr)^{c}\,\Pp(\text{at least }2k\text{ pieces}),
\]
and \eqref{eq:cross} holds with \(\lambda_n=c\lceil n/2\rceil\). Lemmas~\ref{lem:K} and~\ref{lem:ui} follow as before.

\emph{The limit.} By \cite[Theorem~1.1(ii)]{OAI} the interfaces in the plane converge in law to \(\GC\) with \(\kappa=4\pi/\arccos(-\sqrt q/2)\). The topology there uses \(\eps\)-matchings. These are bijections between a part of one collection and a part of the other which move each loop by at most \(\eps\) and cover all loops of diameter larger than \(\eps\) in both collections, both measured in the spherical metric. In a bounded part of the plane this metric is comparable with the Euclidean one, and we use only loops that meet a fixed disc. So two interfaces cannot converge to the same loop unless this loop occurs twice in the limit, and Lemma~\ref{lem:merge} is not needed. The loops of \(\CLE_\kappa\) have dimension \(1+\kappa/8<2\) \cite{Beffara}, so their area is zero. The rest of the proof is the same, and gives \(A\,n(A)\to C_\kappa\). \qed

\section{Limits of the results}

Theorem~\ref{thm:perc} is for the triangular lattice, where the scaling limit of the loops is a published theorem. We have no estimate for the speed of convergence in it.

The loops of the critical Ising model in a domain with plus boundary conditions converge to \(\CLE_3\) \cite{BH}. So Theorem~\ref{thm:cle} with \(\kappa=3\) describes the small areas in this limit, after the mesh size has tended to zero. We make no statement about Ising clusters on the lattice, in the plane. We also do not count the loops of one kind separately in Theorem~\ref{thm:cle}. The areas here are those enclosed by the outer boundary, with all holes filled. The number of sites of a cluster behaves differently.

\section*{AI assistance}
AI tools were used to develop the proofs, search the literature, carry out separate informal checks of the arguments and draft the manuscript. These checks do not constitute peer review or formal verification.

\end{document}